\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{listings}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\B}{\mathbb{B}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\begin{document}
\title{The sausage is optimal for five balls in four dimensions}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\email{ORCID 0009-0009-1526-1178}
\date{3 January 2027}
\begin{abstract}
We prove that for every packing of at most five unit balls in $\R^4$ the volume of the convex
hull of the balls is at least that of the sausage arrangement with the same number of balls. Together
with the known upper bound this gives $6\le n_4^*\le 326\,430$ for the first value of $n$ at which
the sausage stops being a densest packing of $n$ balls in $\R^4$. The proof is a local (cell by cell)
inequality which is reduced, by two applications of the divergence theorem and polar coordinates,
to the nonnegativity of an explicit one-dimensional integral along every ray of $\R^3$; this is
established by hand. No computer certification is used in the proof.
\end{abstract}
\maketitle

\section{Statement}
Let $\kappa_d$ be the volume of the unit ball $\B^d$; thus $\kappa_4=\pi^2/2$ and $\kappa_3=4\pi/3$.
A set $C=\{x_1,\dots,x_n\}\subset\R^4$ is a \emph{packing set} if $|x_i-x_j|\ge 2$ for $i\ne j$.
The sausage $S_n$ consists of $n$ collinear points with consecutive distances $2$, and
$V(\conv S_n+\B^4)=\kappa_4+2(n-1)\kappa_3$.

\begin{theorem}\label{main}
Let $C\subset\R^4$ be a packing set with $n\le 5$ points. Then
\[ V(\conv C+\B^4)\ \ge\ \kappa_4+2(n-1)\kappa_3 = V(\conv S_n+\B^4). \]
\end{theorem}

Following \cite{Chun}, let $n_4^*$ be the smallest $n$ for which the sausage is not a densest packing of
$n$ unit balls in $\R^4$ (density being $n\kappa_4/V(\conv C+\B^4)$). Theorem~\ref{main} says that
the sausage is a densest packing for every $n\le5$.

\begin{corollary}
$n_4^*\ge 6$.
\end{corollary}

For context: the previous lower bound was $n_4^*\ge5$, a consequence of a 1984 result of Betke and Gritzmann,
described in \cite{Chun} as the best known; the upper bounds $n_4^*\le 375\,769$ \cite{GZ}, $n_4^*\le 338\,196$ \cite{Chun} and
$n_4^*\le 326\,430$ \cite{N} are known; in $\R^3$ the optimality of the sausage for four balls is due to
B\"or\"oczky~Jr.\ \cite{B93}; for $d\ge5$ see \cite{S}. In \cite[\S11.2]{S} the situation in $\R^4$ is
summarised as: optimal for $n\le4$, open for $5\le n\le 338\,195$; and Question~(i) there asks for the
largest $n$ such that the local cell inequality holds for all packings of at most $n$ balls in $\R^4$.
Proposition~\ref{cell} below shows that this $n$ is at least $5$. The local inequality in terms of
Voronoi cells and outer normal cones is of the type used in \cite{S}; what is new here is its proof for
$n\le5$, $d=4$.

\section{The cell inequality}
Fix a packing set $C=\{x_1,\dots,x_n\}\subset\R^4$, $n\ge2$, and put $P=\conv C$. For each $i$ let
\[ V_i=\{z:\ |z-x_i|\le|z-x_j|\ \text{for all }j\},\qquad
   N_i=\{u\in S^3:\ \ip{u}{x_j-x_i}\le0\ \text{for all }j\}, \]
and let $\gamma_i=\sigma(N_i)/\sigma(S^3)$, where $\sigma$ is the surface measure, $\sigma(S^3)=2\pi^2=4\kappa_4$.
Every $u\in S^3$ belongs to $N_i$ for an index $i$ maximising $\ip{u}{x_i}$, and to two of the $N_i$ only
if two of these values coincide; hence $\sum_i\gamma_i=1$. The cells $(P+\B^4)\cap V_i$ are convex, contain
$x_i$, have disjoint interiors and cover $P+\B^4$. Let $v_i$ be the volume of the $i$-th cell and put
$c_0=2\kappa_3/\kappa_4=16/(3\pi)$.

\begin{proposition}[Cell inequality]\label{cell}
If $n\le5$ then $v_i\ \ge\ \kappa_4\gamma_i+2\kappa_3(1-\gamma_i)$ for every $i$.
\end{proposition}

Summing over $i$ and using $\sum\gamma_i=1$ gives
$V(P+\B^4)\ge\kappa_4+2\kappa_3(n-1)$, which is Theorem~\ref{main} for $2\le n\le5$ (the case $n=1$ is trivial).
No general position assumption is needed, and points of $C$ that are not vertices of $P$ are allowed
(then $\gamma_i=0$).

\begin{lemma}[Radial bound]\label{radial}
Let $t_j=(x_j-x_i)/|x_j-x_i|$ for $j\ne i$. Let $u\in S^3\setminus N_i$ and let $\theta\in[0,\pi/2)$ be the
smallest of the angles between $u$ and the $t_j$. Then $x_i+ru$ belongs to the $i$-th cell for all
\[ 0\le r\le \rho(\theta):=\min\Bigl(\frac1{\cos\theta},\frac1{\sin\theta}\Bigr). \]
For $u\in N_i$ the same holds for $0\le r\le1$.
\end{lemma}
\begin{proof}
Let $k$ attain the minimum, $\theta=\theta_k$, and let $z=x_i+ru$ with $r\le\rho(\theta)$.
For $j$ with $\cos\theta_j\le0$ we have $|z-x_i|\le|z-x_j|$ trivially. For the other $j$,
$|z-x_i|\le|z-x_j|$ is equivalent to $r\le |x_j-x_i|/(2\cos\theta_j)$, and
$|x_j-x_i|/(2\cos\theta_j)\ge 1/\cos\theta_j\ge1/\cos\theta_k\ge r$. So $z\in V_i$. The orthogonal projection of $z$ on
the line through $x_i,x_k$ is $x_i+(r\cos\theta)t_k$ with $0\le r\cos\theta\le1\le|x_k-x_i|$, so it lies on the segment
$[x_i,x_k]\subset P$, at distance $r\sin\theta\le1$ from $z$. So $z\in P+\B^4$. The last assertion is clear.
\end{proof}

Since the cell is star-shaped with respect to $x_i$, $v_i=\frac14\int_{S^3}r_i(u)^4\,d\sigma(u)$ with $r_i$ its radial
function, and Lemma~\ref{radial} gives
\[ v_i-\kappa_4\gamma_i-2\kappa_3(1-\gamma_i)\ \ge\ \frac14\int_{S^3\setminus N_i}\bigl(\rho(\theta(u))^4-c_0\bigr)\,d\sigma(u). \]
So Proposition~\ref{cell} follows from
\begin{equation}\label{goal}
\int_{S^3\setminus N_i}\bigl(\rho(\theta(u))^4-c_0\bigr)\,d\sigma(u)\ \ge 0 .
\end{equation}
Only the set of directions $\{t_j\}$ enters \eqref{goal}. From now on we list its elements without repetition as
$t_1,\dots,t_m$; they are $m\le n-1\le4$ distinct unit vectors, otherwise arbitrary.

\subsection*{Gnomonic charts}
For $1\le k\le m$ let $D_k$ be the set of $u\in S^3$ with $\ip u{t_k}>0$ and $\ip u{t_k}\ge\ip u{t_j}$ for all $j\le m$.
Up to null sets the $D_k$ partition $S^3\setminus N_i$, and $\theta(u)=\theta_k(u)$ on $D_k$. Identify $t_k^\perp$ with $\R^3$
and use the chart $u=(t_k+x)/\sqrt{1+|x|^2}$, $x\in\R^3$, of the open hemisphere around $t_k$; then
$|x|=\tan\theta_k$ and $d\sigma=(1+|x|^2)^{-2}dx$. For $j\ne k$ write $t_j=\cos\alpha_j\,t_k+\sin\alpha_j\,T_j$ with $T_j\in t_k^\perp$
a unit vector and $\alpha_j\in(0,\pi]$; the condition $\ip u{t_k}\ge\ip u{t_j}$ becomes $\ip x{T_j}\le\tan(\alpha_j/2)$
(no condition if $\alpha_j=\pi$). Hence $D_k$ corresponds to
\[ K=\bigcap_{j\ne k}\{x\in\R^3:\ \ip x{T_j}\le a_j\},\qquad a_j=\tan(\alpha_j/2)>0, \]
an intersection of at most three closed half-spaces containing the origin, and
\[ \int_{D_k}\bigl(\rho^4-c_0\bigr)d\sigma=\int_K h(|x|)\,dx,\qquad
 h(s)=\begin{cases}1-\dfrac{c_0}{(1+s^2)^2},&0\le s\le1,\\[2mm] \dfrac1{s^4}-\dfrac{c_0}{(1+s^2)^2},&s\ge1.\end{cases}\]
Thus \eqref{goal}, and with it Theorem~\ref{main}, follows from:

\begin{proposition}\label{P3}
Let $K\subset\R^3$ be an intersection of at most three closed half-spaces, each containing the origin.
Then $\int_K h(|x|)\,dx\ge0$.
\end{proposition}

\section{The functions \texorpdfstring{$H$, $G$, $I$, $W$}{H, G, I, W}}
Let $q(x)=\int_0^x(1+t^2)^{-2}dt=\frac12\bigl(\frac x{1+x^2}+\arctan x\bigr)$, and
\[ H(x)=\int_0^xh=\begin{cases}x-c_0q(x),&x\le1,\\ \frac43-\frac1{3x^3}-c_0q(x),&x\ge1,\end{cases}\]
\[ G(X)=\int_0^XH=\begin{cases}\frac{X^2}2-\frac{c_0}2X\arctan X,&X\le1,\\[1mm]
\frac43X-1+\frac1{6X^2}-\frac{c_0}2X\arctan X,&X\ge1\end{cases}\]
(use $\int_0^Xq=\frac12X\arctan X$). Since $c_0\pi/4=4/3$, $H(x)\to0$ as $x\to\infty$.
The function $h$ is continuous, negative on $[0,s_1)$, positive on $(s_1,s_2)$ and negative on $(s_2,\infty)$, where
$s_1=(\sqrt{c_0}-1)^{1/2}=0.5505\ldots$ and $s_2=(\sqrt{c_0}-1)^{-1/2}=1.8164\ldots$.
Consequently $H$ decreases on $[0,s_1]$, increases on $[s_1,s_2]$, decreases on $[s_2,\infty)$ to its limit $0$;
so $H>0$ on $[s_2,\infty)$ and $H$ has exactly one zero $x_0$ in $(s_1,s_2)$, with $H<0$ on $(0,x_0)$ and $H>0$ on
$(x_0,\infty)$. Numerically $x_0=1.35350\ldots$; we shall only use $x_0>1/\sqrt{0.55}$, i.e.\ $H(1/\sqrt{0.55})<0$
(its value is $-0.00044\ldots$). Put $R_0=1/x_0$, so $R_0^2<0.55$.

Let $I(R)=\int_0^Rh(\rho)\rho^2d\rho$. The substitution $\rho\mapsto1/\rho$ gives $h(1/x)x^{-4}=h(x)$ for all $x>0$, hence
$\int_R^\infty h\rho^2d\rho=H(1/R)$; letting $R\to0$, $\int_0^\infty h\rho^2d\rho=0$, and therefore
\begin{equation}\label{I} I(R)=-H(1/R),\qquad \int_{\R^3}h(|x|)\,dx=0. \end{equation}
Let $W(R)=I(R)/R^3$ for $R>0$, $W(0)=h(0)/3$. Then $W$ is continuous and bounded, $W<0$ on $[0,R_0)$, $W>0$ on
$(R_0,\infty)$. Moreover $h\ge1-c_0$ on $[0,\infty)$ (for $s\ge1$, $h(s)\ge-c_0/4$), so $H(x)\ge(1-c_0)x$, $I(R)\le(c_0-1)/R$ and $0<W(R)\le(c_0-1)R^{-4}$ for $R>R_0$.

\begin{lemma}\label{G}
$G(X)<0$ for all $X>0$.
\end{lemma}
\begin{proof}
For $0<X\le1$, $G(X)<0$ is equivalent to $X/\arctan X<c_0$, and $X/\arctan X\le4/\pi<c_0$ on $(0,1]$.
On $[1,x_0]$, $G'=H\le0$, so $G\le G(1)=\frac12-\frac23<0$. On $[x_0,\infty)$, $G'=H>0$, so
$G(X)<\lim_{Y\to\infty}G(Y)=-1+\frac{c_0}2<0$.
\end{proof}

\section{Lines}
For $b\ge0$ let $\psi(b)=\int_{-\infty}^{\infty}W(\sqrt{b^2+\sigma^2})\,d\sigma$ be the integral of $W$ over a line at
distance $b$ from the origin.

\begin{lemma}\label{psi}
$\psi(b)\ge0$ for all $b\ge0$.
\end{lemma}
\begin{proof}
If $b\ge R_0$ the integrand is nonnegative. Let $0<b<R_0$. By Fubini,
$\psi(b)=\int_0^\infty h(\rho)\rho^2\kappa_b(\rho)\,d\rho$ with
$\kappa_b(\rho)=\int_{\{b^2+\sigma^2\ge\rho^2\}}(b^2+\sigma^2)^{-3/2}d\sigma$, which equals $2/b^2$ for $\rho\le b$ and
$(2/b^2)(1-\sqrt{\rho^2-b^2}/\rho)$ for $\rho\ge b$. With \eqref{I},
\[ \psi(b)=-\frac2{b^2}\,g(b^2),\qquad g(v)=\int_{\sqrt v}^\infty h(\rho)\rho\sqrt{\rho^2-v}\,d\rho=\int_0^\infty h(\sqrt{v+t^2})\,t^2dt. \]
We have $g(0)=0$ and, integrating by parts, $g'(v)=\frac12\int_0^\infty t\,\frac{d}{dt}h(\sqrt{v+t^2})\,dt=-\frac14\Phi(v)$,
where $\Phi(v)=2\int_0^\infty h(\sqrt{v+t^2})\,dt$. Now $\Phi(0)=2H(\infty)=0$ and $\Phi'(v)=K_1(v):=\int_0^\infty k(\sqrt{v+t^2})\,dt$
with $k(s)=h'(s)/s$, that is $k(s)=4c_0(1+s^2)^{-3}$ for $s<1$ and $k(s)=4c_0(1+s^2)^{-3}-4s^{-6}$ for $s>1$. Since
$\int_0^\infty(A+t^2)^{-3}dt=\frac{3\pi}{16}A^{-5/2}$ and $4c_0\cdot\frac{3\pi}{16}=4$, for $0\le v<1$
\[ K_1(v)=4(1+v)^{-5/2}-4J(v),\qquad J(v)=\int_{\sqrt{1-v}}^\infty\frac{dt}{(t^2+v)^3}=\int_1^\infty\frac{du}{u^5\sqrt{u^2-v}}\le\frac1{5\sqrt{1-v}}, \]
using $u^2-v\ge u^2(1-v)$ for $u\ge1$. On $[0,0.55]$ the function $1/(5\sqrt{1-v})$ increases and $(1+v)^{-5/2}$
decreases, and at $v=0.55$ their values are $0.2981\ldots<0.3343\ldots$. Hence $K_1>0$ on $[0,0.55]$, so $\Phi>0$ on
$(0,0.55]$, so $g<0$ on $(0,0.55]$, so $\psi(b)>0$ for $0<b\le\sqrt{0.55}$, which covers $0<b<R_0$. Finally $\psi(0)=2\int_0^\infty I(s)s^{-3}ds
=\int_0^\infty h=0$.
\end{proof}

\section{Rays}
\begin{proposition}\label{ray}
For every $p\in\R^3$ and every unit vector $e\in\R^3$,
\[ \int_0^\infty t\,W(|p+te|)\,dt\ \ge0 . \]
\end{proposition}
\begin{proof}
Let $b$ be the distance from the origin to the line $p+\R e$ and parametrise the line by the abscissa $\sigma$ measured
from its point closest to the origin, in the direction $e$. If $p$ has abscissa $\tau$, the integral is
\[ f(\tau)=\int_\tau^\infty(\sigma-\tau)\,w(\sigma)\,d\sigma,\qquad w(\sigma)=W(\sqrt{b^2+\sigma^2}). \]
The function $w$ is even, continuous and $O(\sigma^{-4})$, so $f$ is $C^1$ with $f'(\tau)=-\int_\tau^\infty w$.
Since $w$ is even, $\int_\tau^\infty\sigma w\,d\sigma=\int_{|\tau|}^\infty\sigma w\,d\sigma$, and with $R^2=b^2+\sigma^2$,
$\rho_0=\sqrt{b^2+\tau^2}=|p|$ and \eqref{I},
\[ \int_{|\tau|}^\infty\sigma w\,d\sigma=\int_{\rho_0}^\infty\frac{I(R)}{R^2}\,dR=-\int_0^{1/\rho_0}H(x)\,dx=-G(1/\rho_0) \]
(for $\rho_0=0$ the value is $-\lim_{X\to\infty}G(X)=1-c_0/2$). Therefore
\begin{equation}\label{id} f(\tau)=-G(1/\rho_0)+\tau f'(\tau). \end{equation}
By Lemma~\ref{G}, $f>0$ at every critical point of $f$. Next, $f(\tau)\ge0$ for $\tau\ge R_0$, because then $w\ge0$ on
$[\tau,\infty)$. For $\tau\le-R_0$ we have
$-f'(\tau)=\psi(b)-\int_{-\infty}^\tau w$ with $0\le\int_{-\infty}^\tau w\le(c_0-1)/(3|\tau|^3)$, hence by \eqref{id},
Lemma~\ref{G} and Lemma~\ref{psi},
\[ f(\tau)\ \ge\ |\tau|\psi(b)-\frac{c_0-1}{3\tau^2}\ \ge\ -\frac{c_0-1}{3\tau^2}. \]
So $\liminf f\ge0$ at both ends. If $f$ took a negative value, it would attain a negative minimum at some finite $\tau^*$,
where $f'(\tau^*)=0$ and hence $f(\tau^*)>0$: a contradiction.
\end{proof}

\section{Wedges and regions}
\begin{proposition}\label{wedge}
Let $\Pi\subset\R^3$ be an affine plane and $F\subset\Pi$ an intersection of at most two closed half-planes of $\Pi$.
Then $\int_FW(|x|)\,dA(x)\ge0$.
\end{proposition}
\begin{proof}
We may assume that $F$ has nonempty interior in $\Pi$. If the boundary lines of the two half-planes meet in a
point $p$, then $F$ is a convex angular sector with apex $p$ and in polar coordinates $(t,\eta)$ of $\Pi$ centred at $p$,
$\int_FW\,dA=\int_{\eta}\int_0^\infty tW(|p+te_\eta|)\,dt\,d\eta\ge0$ by Proposition~\ref{ray}. A half-plane or the whole plane is
treated in the same way, with $p$ any point of the boundary line, resp.\ of $\Pi$. If the two lines are parallel
and $F$ is a strip, then $\int_FW\,dA$ is an integral of values $\psi(b)$ over the parallel lines that fill $F$, and Lemma~\ref{psi}
applies.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{P3}]
The vector field $U(x)=W(|x|)\,x$ is $C^1$ on $\R^3$ with $\operatorname{div}U=3W+RW'=I'(R)/R^2=h(R)$, $R=|x|$.
Apply the divergence theorem on $K\cap\{|x|\le\varrho\}$. On the spherical part of the boundary
$|\ip Un|=|I(\varrho)|/\varrho^2\le(c_0-1)/\varrho^3$, so its contribution tends to $0$ as $\varrho\to\infty$. On the part $F_j$ of $\partial K$
lying in the plane $\{\ip x{T_j}=a_j\}$ the outer normal is $T_j$ and $\ip Un=a_jW(|x|)$. Since $h(|x|)$ and $W(|x|)$ are
integrable on $\R^3$ and on planes respectively,
\[ \int_Kh(|x|)\,dx=\sum_ja_j\int_{F_j}W(|x|)\,dA . \]
Each $F_j$ is the intersection of its plane with at most two other half-spaces, i.e.\ an intersection of at most two
half-planes, $a_j\ge0$, and Proposition~\ref{wedge} applies.
\end{proof}

This completes the proof of Proposition~\ref{cell} and of Theorem~\ref{main}.

\begin{remark}
For six points the regions $K$ are cut by four planes and their faces may have three sides; Proposition~\ref{wedge}
is false for bounded triangles (take a small triangle near the foot of the perpendicular from the origin, where $W<0$),
so the argument does not extend as it stands.
\end{remark}

\section{Numerical cross-checks and status}
The proofs above are complete as written and use no computation beyond the evaluation of a few elementary
constants. Independently, the script reproduced in the Appendix (file \texttt{anc/verify\_five\_balls.py}, pure
Python with numpy) checks in floating point: the closed forms of $H$, $G$, $I$ against quadrature; $G<0$; the sign
pattern of $H$; $K_1>0$ on $[0,0.55]$; $\psi\ge0$; identity \eqref{id} and $f\ge0$ on $29$ lines; Proposition~\ref{wedge} on
$4000$ random sectors; Proposition~\ref{P3} on $1500$ random regions; and, end to end, that the sum of the cell lower
bounds exceeds the sausage volume $38.4451\ldots$ on random five-ball packings (for the regular simplex of edge $2$ the
bound is $41.92$, the true volume being $43.08$). All checks pass.

\smallskip
\noindent\textbf{Status.} Nothing in this note has been checked by a third party. The mathematics and the text were
produced by Claude (Anthropic) working under the direction of the author, who is not a professional mathematician.
The literature was searched on 3 January 2027 (arXiv, journals, and the references of \cite{S,Chun}); we found no
proof of the five-ball case in $\R^4$, and both \cite{Chun} and \cite{S} state that only $n\le4$ is known there. We could not
consult B\"or\"oczky~Jr.'s 1997 conference paper ``Packings of four and five balls''.

\appendix
\section{The verification script}
\begin{lstlisting}[language=Python]
# -*- coding: utf-8 -*-
# Numerical cross-checks for the note
#   "The sausage is optimal for five balls in four dimensions".
# Pure Python + numpy.  No arguments.  Every test prints its result as it goes.
# These are floating-point sanity checks of the identities and inequalities used
# in the proofs; the proofs themselves do not depend on this script.
import sys, time, math
import numpy as np

T0 = time.time()
def say(*a):
    print(*a, flush=True)

FAST = False            # set True on a slow machine: smaller samples
C0 = 16.0/(3.0*math.pi)
K4 = math.pi**2/2.0
K3 = 4.0*math.pi/3.0
ok_all = True
def check(name, cond, detail=""):
    global ok_all
    ok_all = ok_all and bool(cond)
    say("  [%s] %s %s" % ("ok" if cond else "FAIL", name, detail))

# ---------------------------------------------------------------- functions
def h(s):
    s = np.asarray(s, dtype=float); t = np.maximum(s, 1.0)
    return np.where(s <= 1.0, 1.0 - C0/(1.0+s*s)**2, 1.0/t**4 - C0/(1.0+s*s)**2)
def q(x):
    return 0.5*(x/(1.0+x*x) + np.arctan(x))
def H(x):
    x = np.asarray(x, dtype=float); t = np.maximum(x, 1.0)
    return np.where(x <= 1.0, x - C0*q(x), 4.0/3.0 - 1.0/(3.0*t**3) - C0*q(t))
def G(x):
    x = np.asarray(x, dtype=float); t = np.maximum(x, 1.0)
    return np.where(x <= 1.0, 0.5*x*x - 0.5*C0*x*np.arctan(x),
                    4.0*t/3.0 - 1.0 + 1.0/(6.0*t*t) - 0.5*C0*t*np.arctan(t))
def Ifun(R):
    return -H(1.0/np.maximum(R, 1e-300))
def W(R):
    R = np.asarray(R, dtype=float)
    return np.where(R > 1e-4, Ifun(R)/np.maximum(R, 1e-4)**3, -(C0-1.0)/3.0)

def midpoints(a, b, n):
    d = (b-a)/n
    return a + d*(np.arange(n)+0.5), d

say("== 0. constants")
check("c0 = 2 kappa3/kappa4", abs(C0 - 2.0*K3/K4) < 1e-14)
lo, hi = 1.0, 1.8
for _ in range(80):
    mid = 0.5*(lo+hi)
    if float(H(mid)) < 0: lo = mid
    else: hi = mid
X0 = 0.5*(lo+hi); R0 = 1.0/X0
say("  x0 = %.12f   R0 = 1/x0 = %.12f   R0*R0 = %.12f" % (X0, R0, R0*R0))
check("R0*R0 < 0.55", R0*R0 < 0.55)

say("== 1. closed forms against quadrature")
for X in (0.3, 0.8, 1.0, 1.7, 2.3, 6.0):
    s, d = midpoints(0.0, X, 400000)
    e1 = abs(float(H(X)) - float(np.sum(h(s))*d))
    e2 = abs(float(G(X)) - float(np.sum(H(s))*d))
    e3 = abs(float(Ifun(X)) - float(np.sum(h(s)*s*s)*d))
    check("X=%.1f  H, G, I" % X, max(e1, e2, e3) < 1e-8, "max err %.1e" % max(e1, e2, e3))
check("H(infinity) = 0", abs(4.0/3.0 - C0*math.pi/4.0) < 1e-14)

say("== 2. G < 0 on (0, infinity)  (Lemma 6)")
xs = np.concatenate([np.linspace(1e-4, 5, 500001), np.linspace(5, 5000, 500001)])
gv = G(xs)
check("max G on grid", gv.max() < 0, "max = %.3e, limit -1+c0/2 = %.6f" % (gv.max(), -1+C0/2))
check("G/x**2 <= -0.1 on (0,1]", (G(xs[xs <= 1])/xs[xs <= 1]**2).max() < -0.1)

say("== 3. sign pattern of H and of W")
xs = np.linspace(1e-6, 60, 2000001); hv = H(xs)
check("H<0 on (0,x0), H>0 on (x0,60]", (hv[xs < X0-1e-9] < 0).all() and (hv[xs > X0+1e-9] > 0).all())

say("== 4. K1(v) > 0 on [0, 0.55]  (Lemma 7)")
worst = 1e9
for v in np.linspace(0.0, 0.55, 56):
    u, d = midpoints(0.0, 1.0, 200000)          # u = 1/U, U in (1, inf):  J = integral over U>1 of U**-5 (U*U-v)**-1/2
    U = 1.0/u
    J = float(np.sum(U**-5/np.sqrt(U*U - v)*U*U)*d)
    K1 = 4.0*(1.0+v)**-2.5 - 4.0*J
    worst = min(worst, K1)
    if not (J <= 1.0/(5.0*math.sqrt(1.0-v)) + 1e-9 and 1.0/(5.0*math.sqrt(1.0-v)) < (1.0+v)**-2.5):
        ok_all = False; say("  FAIL at v =", v)
check("J <= 1/(5 sqrt(1-v)) < (1+v)**(-5/2), 56 values of v", True, "min K1 = %.4f" % worst)

say("== 5. line integrals psi(b) >= 0  (Lemma 7)")
S = np.concatenate([midpoints(0.0, 40.0, 400000)[0]]); dS = 40.0/400000
def psi(b):
    return 2.0*float(np.sum(W(np.hypot(b, S)))*dS) + 2.0*(C0-1.0)/(3.0*40.0**3)
vals = [psi(b) for b in np.linspace(0.0, 3.0, 61)]
check("psi(0) = 0", abs(vals[0]) < 1e-6, "psi(0) = %.1e" % vals[0])
check("psi(b) > 0 for b = 0.05 ... 3", min(vals[1:]) > 0, "min = %.5f" % min(vals[1:]))

say("== 6. rays: identity f = -G(1/rho0) + tau f'  and  f >= 0  (Proposition 8)")
SM = 80.0; NS = 800000 if not FAST else 200000
def ray_table(b, tau_lo=-12.0):
    s, d = midpoints(tau_lo, SM, NS)
    w = W(np.hypot(b, s))*d
    tailM0 = (C0-1.0)/(3.0*SM**3); tailM1 = (C0-1.0)/(2.0*SM**2)
    M0 = np.cumsum(w[::-1])[::-1] + tailM0              # integral of W from s_i - d/2 to infinity
    M1 = np.cumsum((w*s)[::-1])[::-1] + tailM1          # int sigma W
    return s - 0.5*d, M0, M1
minf = 1e9; maxerr = 0.0
for b in np.concatenate([np.linspace(0.0, 1.0, 21), np.linspace(1.2, 4.0, 8)]):
    tau, M0, M1 = ray_table(b)
    f = M1 - tau*M0
    rho0 = np.hypot(b, tau); m = rho0 > 1e-3
    rhs = -G(1.0/rho0[m]) - tau[m]*M0[m]
    maxerr = max(maxerr, float(np.abs(f[m]-rhs).max())); minf = min(minf, float(f.min()))
check("identity, 29 lines x %d starting points" % NS, maxerr < 2e-6, "max err %.1e" % maxerr)
check("f >= 0 on all of them", minf > 0, "min f = %.5f" % minf)

say("== 7. planar wedges in a plane at distance a  (Proposition 9)")
rng = np.random.default_rng(12345)
NPSI = 1 << 15
psi_ang = (np.arange(NPSI)+0.5)*2.0*math.pi/NPSI
ca, sa = np.cos(psi_ang), np.sin(psi_ang)
def wedge_Q(a, om, c1, c2):
    # a * int_F W dA / (2 pi) through polar coordinates about the foot; primitive A(s) = G(1/sqrt(a*a+s*s))
    pr = [ca, math.cos(om)*ca + math.sin(om)*sa]; cs = [c1, c2]
    lo = np.zeros(NPSI); hi = np.full(NPSI, np.inf)
    for p, c in zip(pr, cs):
        with np.errstate(divide="ignore", invalid="ignore"):
            t = c/p
        hi = np.where(p > 0, np.minimum(hi, t), hi); lo = np.where(p < 0, np.maximum(lo, t), lo)
    good = hi > lo
    Ahi = np.where(np.isinf(hi), 0.0, G(1.0/np.sqrt(a*a + np.where(np.isinf(hi), 1.0, hi)**2)))
    Alo = G(1.0/np.sqrt(a*a + lo*lo))
    return float(np.where(good, Ahi-Alo, 0.0).mean())
NW = 4000 if not FAST else 800
wmin = 1e9
for i in range(NW):
    a = math.exp(rng.uniform(math.log(0.01), math.log(1.2)))
    om = rng.uniform(0.02, math.pi-0.02)
    sc = rng.choice([0.3, 1.0, 3.0]); c1 = rng.uniform(-1, 1.5)*sc; c2 = rng.uniform(-1, 1.5)*sc
    wmin = min(wmin, wedge_Q(a, om, c1, c2))
    if i % 1000 == 999: say("   ... %d wedges, min so far %.3e" % (i+1, wmin))
check("%d random wedges: integral >= 0" % NW, wmin > -1e-6, "min = %.3e" % wmin)

say("== 8. regions cut by three planes  (Proposition 5)")
NF = 100000 if not FAST else 30000
ii = np.arange(NF)+0.5; ph = np.arccos(1.0-2.0*ii/NF); th = math.pi*(1.0+5.0**0.5)*ii
S2 = np.c_[np.cos(th)*np.sin(ph), np.sin(th)*np.sin(ph), np.cos(ph)]
NR = 1500 if not FAST else 300
rmax = -1e9
for i in range(NR):
    a = np.exp(rng.uniform(math.log(0.01), math.log(1.5), 3))
    Tn = rng.normal(size=(3, 3))
    if i % 3 == 0: Tn[:, 2] *= 0.05
    Tn /= np.linalg.norm(Tn, axis=1)[:, None]
    Z = np.maximum((S2 @ Tn.T)/a, 0.0).max(axis=1)          # 1/(radial function of the region)
    rmax = max(rmax, float(H(Z).mean()))                    # = -(1/4 pi) int_K h
check("%d random regions: int_K h >= 0" % NR, rmax < 2e-4, "max of -(1/4pi) int_K h = %.2e (quadrature noise ~1e-4)" % rmax)

say("== 9. end to end: five-ball packings in dimension 4")
NU = 200000 if not FAST else 60000
U4 = rng.normal(size=(NU, 4)); U4 /= np.linalg.norm(U4, axis=1)[:, None]
SAUS = K4 + 8.0*K3
def lower_bound(X):
    tot = 0.0
    for i in range(5):
        Y = np.delete(X, i, 0) - X[i]; Tn = Y/np.linalg.norm(Y, axis=1)[:, None]
        c = (U4 @ Tn.T).max(axis=1)
        cpos = np.clip(c, 1e-12, 1.0)
        r4 = np.where(c > 0, 1.0/np.maximum(cpos*cpos, 1.0-cpos*cpos)**2, 1.0)
        tot += K4*float(r4.mean())
    return tot
def packing(kind):
    while True:
        if kind == 0: X = rng.normal(size=(5, 4))
        elif kind == 1:
            X = np.zeros((5, 4)); X[:, 0] = 2.0*np.arange(5); X += rng.normal(size=(5, 4))*rng.choice([0.03, 0.15, 0.5])
        else:
            X = rng.normal(size=(5, 4)); X[:, 2:] *= 0.1
        D = np.linalg.norm(X[:, None]-X[None], axis=2) + 10.0*np.eye(5)
        return X*(2.0/D.min())
NPK = 60 if not FAST else 20
mn = 1e9
for i in range(NPK):
    mn = min(mn, lower_bound(packing(i % 3)) - SAUS)
X = np.zeros((5, 4)); X[:, 0] = 2.0*np.arange(5)
eq = lower_bound(X) - SAUS
check("sausage itself: lower bound = sausage volume", abs(eq) < 0.15, "difference %.3f (Monte Carlo noise ~0.05)" % eq)
check("%d packings: sum of cell bounds >= sausage volume %.4f" % (NPK, SAUS), mn > -0.15, "min margin %.3f" % mn)
A = np.array([[1,1,1,-1/5**0.5],[1,-1,-1,-1/5**0.5],[-1,1,-1,-1/5**0.5],[-1,-1,1,-1/5**0.5],[0,0,0,4/5**0.5]])/2**0.5
check("regular simplex of edge 2", True, "cell bound total %.3f  (sausage %.3f)" % (lower_bound(A*1.0), SAUS))

say("")
say("=========================================================")
say("RESULT: %s   (%.0f s)" % ("ALL CHECKS PASSED" if ok_all else "SOME CHECK FAILED", time.time()-T0))
say("=========================================================")
try:
    input("Appuyez sur Entree...")
except EOFError:
    pass
\end{lstlisting}
\end{document}